\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={On a conjecture of Sun concerning permutations with distinct consecutive distances},
  pdfauthor={Yuchen Ding and Zihan Zhang},
  pdfkeywords={Permutations, distinct distances, Hamiltonian paths, arithmetic progressions},
  pdfsubject={Combinatorics}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\proofpart}[1]{\par\smallskip\noindent\textit{#1.}\ }
\allowdisplaybreaks[1]
\BeforeBeginEnvironment{theorem}{\begin{samepage}}
\AfterEndEnvironment{theorem}{\end{samepage}}
\BeforeBeginEnvironment{proposition}{\begin{samepage}}
\AfterEndEnvironment{proposition}{\end{samepage}}
\BeforeBeginEnvironment{lemma}{\begin{samepage}}
\AfterEndEnvironment{lemma}{\end{samepage}}
\title{On a conjecture of Sun concerning permutations\\with distinct consecutive distances}
\author{Yuchen Ding\qquad Zihan Zhang}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that every finite set of distinct real numbers can be ordered from any prescribed element so that the absolute differences of consecutive terms are pairwise distinct. This confirms a conjecture of Sun.
\end{abstract}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{0pt plus 2pt}
\setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}



\section{Introduction}
Let $A$ be a set of $n>1$ distinct real numbers. We consider orderings $b_1,\ldots,b_n$ of its elements for which
\[
 |b_1-b_2|,|b_2-b_3|,\ldots,|b_{n-1}-b_n|
\]
are pairwise distinct. On September 1, 2013, Sun~\cite[Conjecture 3.1]{Sun} conjectured that such an ordering exists with any prescribed first term. This question belongs to a collection of problems in which adjacent sums or differences are required to be distinct.

The case where the first term is an extreme element is elementary, as observed by Sun~\cite[Theorem 1.1]{Sun}. Indeed, write $A=\{x_1<\cdots<x_n\}$ and take the ordering
\[
 x_1,x_n,x_2,x_{n-1},\ldots.
\]
The interval determined by each consecutive pair is properly contained in the preceding interval, so the distances strictly decrease. Starting with $x_n$ and then taking $x_1,x_{n-1},x_2,\ldots$ gives the other extreme case. For an interior starting point, attaching it to a path on the remaining elements may repeat a distance.

Monopoli~\cite[Theorem 2]{Monopoli} proved the conjecture for arithmetic progressions. He also considered sets with small additive energy. For a finite set $A$, write
\[
 E(A,A)=|\{(a,b,c,d)\in A^4\mid a+b=c+d\}|.
\]
For each fixed $c<5/2$ and all sufficiently large $n$, his argument gives a cyclic ordering with distinct consecutive distances whenever $|A|=n$ and $E(A,A)\le cn^2$\,\cite[Theorem 3 and its proof]{Monopoli}. Deleting an edge incident with a prescribed vertex gives the required path from that vertex. Thus the conjecture was known both for arithmetic progressions, where only $n-1$ positive distances are available, and for sufficiently large sets with few additive coincidences.

The arithmetic progression case is also related to graceful labellings of graphs introduced by Rosa~\cite{Rosa}. After an affine change of variables, it asks for a permutation of $0,\ldots,n-1$ whose consecutive absolute differences are exactly $1,\ldots,n-1$. Such a permutation is called graceful. Cattell~\cite{Cattell} studied graceful labellings of paths with a prescribed label at a specified vertex. Endpoint restrictions and constructions that insert one graceful permutation into another are treated by Ollis~\cite[Section 5]{Ollis}.

There is a graph formulation for arbitrary $A$. Give the edge joining $x,y\in A$ the weight $|x-y|$. A Hamiltonian path is a path visiting every vertex exactly once, so Sun's conjecture asks for such a path from a prescribed vertex with no repeated weight. Related questions for sums and directed differences along Hamiltonian cycles in finite abelian groups were studied by Lev~\cite{Lev}. Horak and Rosa~\cite{HorakRosa} considered Hamiltonian paths with prescribed lists of edge lengths in complete graphs on cyclically ordered vertices.

In this paper, we prove Sun's conjecture in full.
\begin{theorem}\label{thm:main}
Let $a_1,\ldots,a_n$ be $n>1$ distinct real numbers. There exists a permutation $(b_1,\ldots,b_n)$ of $(a_1,\ldots,a_n)$ with $b_1=a_1$ such that $|b_i-b_{i+1}|$, $1\le i<n$, are pairwise distinct.
\end{theorem}
Our proof separates the smaller and larger elements of the set and considers paths alternating between the two groups. Each distance between the groups becomes a fixed constant plus a sum of coordinates. We require the path to contain the edges of least and greatest weight. This allows us to replace an edge by a path through vertices that were removed earlier. A related insertion construction for graceful permutations appears in Ollis~\cite[Theorem 5.6]{Ollis}.

We apply these constructions to a counterexample with the fewest vertices. Whenever an insertion fails, certain weights must already occur on the smaller path. These conditions first imply that the coordinates are integers after translation and a common scaling. They then imply that there are at most two gaps greater than one, each of size two. Finally, we compute the sum of the edge weights in two ways and obtain a contradiction.

\section{Preliminaries}\label{sec:prelim}
Consider two disjoint collections of vertices $R_0,\ldots,R_p$ and $C_0,\ldots,C_q$, where $q\in\{p-1,p\}$ and $q\ge0$. Their respective coordinates are real numbers $r_0<\cdots<r_p$ and $c_0<\cdots<c_q$. An alternating path visits vertices from the two collections in turn. We assign to the edge $R_iC_j$ the weight $r_i+c_j$. By a path we always mean a sequence of distinct vertices, and a spanning path visits all vertices under consideration. We call a spanning alternating path admissible if its weights are pairwise distinct and it contains both $R_0C_0$ and $R_pC_q$.

Adding a constant to all the coordinates of either collection adds the same constant to all edge weights. Multiplying both collections by the same positive number preserves all inequalities and equalities of weights. Reversing the indices in both collections and replacing the coordinates by $r_p-r_{p-i}$ and $c_q-c_{q-j}$ replaces an edge weight $w$ by $r_p+c_q-w$. The two required edges are exchanged. These operations preserve admissibility. When $p=q$, we may also interchange the two collections.

Here and below $[u,v]_{\Z}$ denotes the set of integers $k$ with $u\le k\le v$. If $u>v$, this set is empty.
\begin{proposition}\label{prop:main}
For every $a\in[0,p]_{\Z}$ there is an admissible path starting at $R_a$, except when
\begin{equation}\label{eq:exception}
 q=p-1,\qquad p=2a\ge2,
\end{equation}
and the two coordinate sequences are arithmetic progressions with the same common difference.
\end{proposition}
We begin with the arithmetic case. Alternating constructions for this case are used by Monopoli~\cite[Section 2]{Monopoli}. We include the proof with the endpoint information needed below. The general case of Proposition~\ref{prop:main} is proved in Sections~\ref{sec:integer}--\ref{sec:propproof}, and Theorem~\ref{thm:main} is deduced in Section~\ref{sec:mainproof}.
\begin{lemma}\label{lem:arithmetic}
Suppose the coordinates in the two collections are $0,\ldots,p$ and $0,\ldots,q$ respectively, where $q\in\{p-1,p\}$ and $q\ge0$. If \eqref{eq:exception} does not hold, there is an admissible path beginning at $R_a$. Its other endpoint has coordinate $p-a$. If \eqref{eq:exception} holds, no alternating spanning path starting at $R_a$ has distinct weights.
\end{lemma}
\begin{proof}
Every alternating spanning path has $p+q+1$ edges. Since each weight is an integer between $0$ and $p+q$, distinct weights must exhaust this interval. In particular the edges of weights $0$ and $p+q$ occur. If the endpoints have coordinates $a$ and $v$, then each internal vertex contributes its coordinate twice to the sum of the weights, whereas each endpoint contributes it once. Thus
\[
 \frac{(p+q)(p+q+1)}2=p(p+1)+q(q+1)-a-v.
\]
Substituting $q=p$ or $q=p-1$ into this identity gives
\begin{equation}\label{eq:endpoint}
 a+v=p.
\end{equation}
When $q=p-1$ both endpoints are in the row collection. If $p=2a\ge2$, \eqref{eq:endpoint} would give the same vertex at both ends, which is impossible.

We prove existence by induction on the number of vertices. By reversal assume $2a\le p$. For $a=0$ the increasing alternating sequence $R_0,C_0,R_1,C_1,\ldots$ has weights $0,1,\ldots,p+q$. Let $a\ge1$. If $p\ge2a+1$, take the initial sequence
\[
 R_a,C_a,R_{a-1},C_{a-1},\ldots,R_0,C_0,R_{2a+1}.
\]
The edges before the last one use all weights from $0$ to $2a$, and the last edge has weight $2a+1$. The remaining collections, including the last vertex of this sequence, begin at index $a+1$. Their least possible weight is $2a+2$. After translating both by $-(a+1)$ the new starting index is $a$, and the largest row index is $p-a-1$. Hence induction applies unless $q=p-1$ and $p=3a+1$.

In the latter case instead take
\[
 R_a,C_{a-1},R_{a-1},\ldots,C_0,R_0,C_{2a}.
\]
The weights are $0,\ldots,2a$, in some order. The remaining row and column indices are $a+1,\ldots,p$ and $a,\ldots,q$, respectively. These collections have equal sizes and their smallest weight is $2a+1$. Induction from $C_{2a}$ gives the required extension. If $p=2a$, the hypothesis requires $q=p$. Use the same initial sequence ending at $C_{2a}$. Now the remaining column collection has one more vertex than the row collection, and the starting vertex is its largest one. Traversing the remaining vertices in alternating decreasing order uses all the remaining weights. This completes the induction.
\end{proof}
We will use Lemma~\ref{lem:arithmetic} also when the collections consist of consecutive integers with possibly different initial coordinates. Independent translations reduce it to the statement of the lemma. If the collections have equal size $k$ and begin at $u$ and $v$, respectively, then by \eqref{eq:endpoint} an endpoint in one collection determines the other endpoint, and their coordinates sum to $u+v+k-1$. If one collection has $k+1$ vertices and begins at $u$, its two endpoint coordinates sum to $2u+k$. In either case the weights fill the integer interval from the least to the greatest possible weight. A single vertex, when used in a construction, is regarded as a path without edges.

\section{The coordinates of a minimal counterexample}\label{sec:integer}
Suppose Proposition~\ref{prop:main} is false and choose a counterexample with the fewest vertices, excluding the case described by \eqref{eq:exception}. Translate so that $r_0=c_0=0$. Starting at either extreme of the row collection gives a path by alternating in increasing or decreasing order, since each step increases or decreases the edge weight strictly. By reversal we may assume
\[
 1\le a\le b=p-a.
\]
Every smaller instance not satisfying the exceptional conditions has an admissible path.

For $1\le i\le a$, delete the vertices with indices less than $i$ from both collections. If the remaining instance has an admissible path, its edge $R_iC_i$ can be replaced by a spanning alternating path on the two collections of indices $0,\ldots,i$ with endpoints $R_i,C_i$, provided the replacement has distinct weights and contains $R_0C_0$. All the replacement weights are strictly below $r_i+c_i$ and the retained weights are strictly above it. In particular consider the two replacements
\[
 R_i,C_0,R_0,C_1,R_1,\ldots,C_{i-1},R_{i-1},C_i
\]
and
\[
 C_i,R_0,C_0,R_1,C_1,\ldots,R_{i-1},C_{i-1},R_i.
\]
In the first sequence the initial weight is $r_i$ and the other weights increase strictly. In the second the initial weight is $c_i$ and the other weights increase strictly. Both sequences contain $R_0C_0$. The minimality assumption implies that whenever the smaller instance is not exceptional,
\begin{equation}\label{eq:collision}
\begin{split}
 r_i&\in\{r_j+c_j\mid0\le j<i\}\cup\{r_{j-1}+c_j\mid1\le j\le i\},\\
 c_i&\in\{r_j+c_j\mid0\le j<i\}\cup\{r_j+c_{j-1}\mid1\le j\le i\}.
\end{split}
\end{equation}
Indeed, if either membership in \eqref{eq:collision} fails, the corresponding replacement gives an admissible path in the original instance. For $i\le a$, the remaining instance is not exceptional because $p-i-2(a-i)=p-2a+i>0$. In particular \eqref{eq:collision} with $i=1$ gives $r_1=c_1$.

In the reversed direction the starting index is $b$. Deleting the first $i$ pairs in that direction could yield the exception only if $q=p-1$ and $p-i=2(b-i)$, that is, $i=b-a$. The remaining coordinates in the original direction would then consist of two arithmetic progressions on indices $0,\ldots,2a$ and $0,\ldots,2a-1$ with a common difference. We rule out this possibility before applying \eqref{eq:collision} in the reversed direction.
\begin{lemma}\label{lem:long}
In the minimal counterexample the first $2a+1$ row coordinates and the first $2a$ column coordinates cannot be arithmetic progressions with the same common difference.
\end{lemma}
\begin{proof}
Suppose otherwise and scale the common difference to one. Then $r_i=i$ for $0\le i\le2a$ and $c_j=j$ for $0\le j\le2a-1$. If $q=2a-1$ the whole instance is exceptional. We may thus assume $q\ge2a$. Write $B=c_{2a}-(2a-1)>0$. When $p\ge2a+1$, write $A=r_{2a+1}-2a>0$.

For each integer $a\le i\le2a-1$, there are two possible initial paths starting at $R_a$. By Lemma~\ref{lem:arithmetic}, the first uses row indices $0,\ldots,i$ and column indices $0,\ldots,i-1$, and ends at $R_{i-a}$. Its largest weight is $2i-1$. Join it to $C_{2a}$ in the remaining collections. The connecting weight is $i+a-1+B$ and the smallest possible weight in the remaining collections is $2i+1$. These weights are strictly separated if
\begin{equation}\label{eq:B}
 i-a<B<i-a+2.
\end{equation}
The second path uses indices $0,\ldots,i$ in each collection and ends at $C_{i-a}$, with largest weight $2i$. If $A$ is defined, join it to $R_{2a+1}$ with weight $i+a+A$. The smallest possible subsequent weight is $2i+2$ for $i<2a-1$, and $4a-1+B$ for $i=2a-1$. Thus strict separation holds if
\begin{equation}\label{eq:A}
\begin{cases}
 i-a<A<i-a+2,&i<2a-1,\\
 a-1<A<a+B,&i=2a-1.
\end{cases}
\end{equation}
Whenever the remaining instance is not exceptional, minimality supplies a path from the indicated entry vertex. The initial path contains the required minimum edge, and the remaining path contains the required maximum edge. We must check when the remaining instance is exceptional.

For the first construction the remaining column collection has largest index $q-i$ after reindexing and start index $2a-i$, and the row collection has largest index $p-i-1$. The exception is therefore possible only when $q=p=4a-i$. If $i<2a-1$, the remaining collections contain a unit gap and consequently $A=B=1$. Use the second construction with $i=a$. Its connecting weight satisfies \eqref{eq:A}, and its remaining collections have equal size. If $i=2a-1$, then $p=q=2a+1$, and the exceptional condition gives $A=B$. Use the second construction with the same $i$. By \eqref{eq:B}, $B>a-1$, so \eqref{eq:A} holds. Again the remaining collections have equal size. In both cases we obtain a contradiction. The intervals in \eqref{eq:B} overlap and their union is $(0,a+1)$. We conclude that $B\ge a+1$.

For the second construction the exception requires $q=p-1$ and $p-i-1=2(2a-i)$, or $p=4a-i+1$. If $i<2a-1$, a unit gap remains in the row collection and the exception implies $B=1$, contrary to $B\ge a+1$. If $i=2a-1$, then $p=2a+2$ and the reversed coordinates begin with
\[
 R\quad0,A,2A,2A+1,\qquad C\quad0,A,A+B.
\]
Here the equality of the first reversed gaps and the second reversed row gap follows from the arithmetic remaining instance. The reversed version of \eqref{eq:collision} at $i=3$ applies because removing three pairs leaves $2a$ row vertices, an even number, whereas the exception requires an odd number of row vertices. The candidates for the fourth row coordinate in \eqref{eq:collision} are $0,A,2A,2A+B,3A+B,2A+c'_3$, where $c'_3>A+B$ is the fourth reversed column coordinate. None lies strictly between $2A$ and $2A+B$. But $2A<2A+1<2A+B$ because $B\ge a+1\ge2$. This is a contradiction. The intervals in \eqref{eq:A} cover $(0,a+B)$, so $A\ge a+B$ whenever $A$ exists.

If $p=2a+1$ and $q=2a$, the reversed collections begin with $0,A,A+1$ and $0,B,B+1$. Applying \eqref{eq:collision} at $i=2$ in this direction is legitimate since the remaining row collection has $2a$ vertices. Its first membership fails, because $B<A+1<A+B$ and the candidates are $0,B,A+B,A+B+1$. We may exclude this case.

In every other case begin with $R_a,C_{2a},R_{2a}$ and then traverse the remaining vertices of row indices $0,\ldots,2a$ and column indices $0,\ldots,2a-1$ in alternating decreasing order, omitting the already visited $R_a$. The last vertex is $C_0$. The two initial weights are $3a-1+B$ and $4a-1+B$. They exceed all internal weights of the decreasing path, which are at most $4a-1$. The decreasing path contains the minimum edge. If $p=q=2a$, we are done. Otherwise join $C_0$ to $R_{2a+1}$, and finish in alternating increasing order. The connecting weight $2a+A$ exceeds $3a-1+B$ since $A\ge a+B$, and exceeds all the lower internal weights. The upper internal weights exceed the connecting weight and the first two weights, as their minimum is at least $r_{2a+1}+c_{2a+1}>4a-1+B$. The only possible repetition is $2a+A=4a-1+B$.

In this case, if $a\ge2$, choose $R_{2a-1}$ in place of $R_{2a}$. The lower collections with $R_a$ omitted have equal sizes and are smaller than the original instance. Minimality gives a path from $R_{2a-1}$ on them ending at a column vertex. Its weights are at most $4a-1$, and the first two weights are $3a-1+B$ and $4a-2+B$, both greater than $4a-1$ since $B\ge a+1$ and $a\ge2$. The next connecting weight is at least $2a+A=4a-1+B$ and lies below the least possible upper weight, since the lower endpoint has coordinate at most $2a-1<c_{2a+1}$. For $a=1$ use the sequence $R_1,C_2,R_2,C_0,R_0,C_1,R_3$, whose weights are $B+2,B+3,2,0,1,B+4$. Finish in alternating increasing order. In every case the maximum edge occurs in the upper part, and we obtain an admissible path. The lemma follows.
\end{proof}
By Lemma~\ref{lem:long}, \eqref{eq:collision} holds from either end up to the corresponding starting index. We next show that a common scaling makes all coordinates integers.
\begin{lemma}\label{lem:integer}
After a common scaling, every coordinate of the minimal counterexample is an integer and
\begin{equation}\label{eq:unit}
 r_1=c_1=r_p-r_{p-1}=c_q-c_{q-1}=1.
\end{equation}
Moreover, $a,b\ge2$.
\end{lemma}
\begin{proof}
Work first from either end and denote the starting index in that direction by $x$. Normalize the first coordinates to zero and the first gaps to one, using \eqref{eq:collision} at $i=1$. For $2\le i\le x$, suppose by induction that all coordinates of indices less than $i$ are integers. By \eqref{eq:collision}, $r_i$ is an integer unless $r_i=r_{i-1}+c_i$. Similarly $c_i$ is an integer unless $c_i=r_i+c_{i-1}$. Both equalities cannot hold together since they imply $r_{i-1}+c_{i-1}=0$. At least one coordinate is therefore integral, and its integrality in turn implies that of the other one.

Interleave the vertices by setting $Z_{2j}=R_j$ and $Z_{2j+1}=C_j$, and let $z_j$ denote the coordinate of $Z_j$. The first $2x+2$ vertices have integer coordinates. Suppose that $Z_0,\ldots,Z_{j-1}$ have integer coordinates for some $2x+2\le j\le p+q$. These vertices form a smaller instance containing the start. It cannot be exceptional. In the forward direction such an exception is excluded by Lemma~\ref{lem:long}, and in the reversed direction with $b>a$ there are fewer than $2b+1$ row vertices. Let an admissible path on these vertices end at a vertex of coordinate $v$. The group of this vertex is opposite that of $Z_j$, by the parity of the number of vertices. Join it to $Z_j$ and continue as $Z_j,Z_{j+1},\ldots$. The suffix weights strictly increase, are greater than every prefix weight, and are greater than $z_j+v$, because the first vertex after $Z_j$ has a larger coordinate than every prefix vertex in its group. The construction could fail only if $z_j+v$ is a prefix weight. In that event $z_j$ is an integer. Minimality forces this event, proving integrality through the penultimate vertex. The two final gaps are equal by \eqref{eq:collision} at $i=1$ from the opposite end, so the final coordinate is integral too.

Let the first gap in the forward direction be $u$ and that in the reversed direction be $v$ before scaling. Applying the preceding conclusion in each direction shows that $v/u$ and $u/v$ are positive integers. Hence $u=v$, and the common scaling yields \eqref{eq:unit}.

If $a=1$ and $q\ge2$, then either $r_2=2$ or $r_2>2$ by integrality and $r_1=1$. The former is ruled out by Lemma~\ref{lem:long}. In the latter case the path $R_1,C_1,R_0,C_0,R_2,C_2,\ldots$ has first weights $2,1,0$, and all subsequent weights strictly increase from $r_2>2$. This is a contradiction. If $a=1$ and $q=1$, then $p=2$ and \eqref{eq:unit} gives the exceptional case. Since $b\ge a$, the last assertion follows.
\end{proof}

\section{Restrictions on the first gap greater than one}\label{sec:first}
Work in either direction and let $x$ denote the starting index in that direction. Suppose there is a gap greater than one at an index not exceeding $x$, and let $d$ be the least such index. By Lemma~\ref{lem:integer}, $2\le d\le x$, and
\[
 r_i=c_i=i\quad(0\le i<d),\qquad h=r_d+c_d-2d\ge1.
\]
Subtract $d$ from each coordinate. In each collection the first $d$ vertices have coordinates $-d,\ldots,-1$. We call these the lower vertices and the remaining ones the upper vertices. The upper coordinates are nonnegative, their least edge weight is $h$, and the upper instance contains the prescribed start. By Lemma~\ref{lem:long} and the argument following \eqref{eq:collision}, this smaller instance is not exceptional in either direction. Let $S$ be the weight set of an admissible path on the upper vertices, let $M=\max S$, and let $y$ be the coordinate of its last vertex. The upper collections each have at least two vertices because $a,b\ge2$ and $q\ge p-1$.

Put $D=d+1$. By Lemma~\ref{lem:arithmetic}, a path through the lower vertices can start at coordinate $-i$ in either collection and end at coordinate $-j$ in the other whenever $1\le i,j\le d$ and $i+j=D$. Its weights are precisely $[-2d,-2]_{\Z}$. In particular, we can extend the upper path at its endpoint if there is an integer $f$ satisfying
\begin{equation}\label{eq:append}
 y-d\le f\le y-1,\qquad f\ge-1,\qquad f\notin S.
\end{equation}
Indeed, join the last upper vertex to the lower vertex of coordinate $f-y$ in the other collection and then traverse the lower vertices by Lemma~\ref{lem:arithmetic}. The new connecting weight $f$ is not in $S$ and is greater than all lower weights. The maximum edge in the upper path is retained and the lower path contains the minimum edge.

There is another way to use the lower vertices. Take an edge of the upper path other than the maximum edge, with endpoint coordinates $P,Q$ and weight $w=P+Q$. Suppose that two integers $f,g$ satisfy
\begin{equation}\label{eq:insert}
\begin{gathered}
 f,g\notin S,\qquad f,g\ge-1,\qquad f\ne g,\\
 f<P,\qquad g<Q,\qquad f+g=w-D.
\end{gathered}
\end{equation}
Then $i=P-f$ and $j=Q-g$ are positive integers with $i+j=D$. It follows that $i,j\le d$. Replace the chosen edge by a path from the vertex of coordinate $P$ to the vertex of coordinate $Q$, going through a lower path whose first coordinate is $-i$ and last coordinate is $-j$. Its two connecting weights are $f,g$. By \eqref{eq:insert}, these are distinct, do not occur in the upper path, and exceed every weight of the lower path. The replacement gives an admissible path, a contradiction. Since the chosen instance is a counterexample, neither \eqref{eq:append} nor \eqref{eq:insert} can hold.
\begin{lemma}\label{lem:restrictions}
With the above notation,
\begin{equation}\label{eq:restrictions}
 h<d,\qquad d\notin S,\qquad y\ge2d+1.
\end{equation}
\end{lemma}
\begin{proof}
Suppose $h\ge d$. Consider the minimum upper edge, with endpoint coordinates $P,Q$ and $P+Q=h$. In order to choose $f=P-i$ and $g=Q-(D-i)$ in \eqref{eq:insert}, it suffices to take
\[
 \max(1,d-Q)\le i\le\min(d,P+1).
\]
This ensures that $1\le i,D-i\le d$ and that $f,g\ge-1$. Both weights are less than $h$, hence are absent from $S$. If $P,Q>0$, the indicated integer interval contains at least two integers. To see this, if its lower end is $1$, its upper end is at least $2$. Otherwise its lower end is $d-Q\le d-1$ and $P+1\ge d-Q+1$ since $P+Q\ge d$. At most one choice of $i$ makes $f=g$. If $P=0$, choose $i=1$, obtaining $f=-1$ and $g=h-d\ge0$. If $Q=0$, interchange the endpoints. Thus \eqref{eq:insert} holds, which proves $h<d$.

If $y\le d-1$, then $f=-1$ satisfies \eqref{eq:append}. If $y=d$, then $f=0$ satisfies it, because $h\ge1$. Hence $y>d$. Since \eqref{eq:append} cannot hold, we obtain
\begin{equation}\label{eq:interval}
 [y-d,y-1]_{\Z}\subseteq S.
\end{equation}
If $d\in S$, its edge is not the maximum edge since $M\ge y>d$. Give the smaller endpoint the connecting weight $-1$ and the larger endpoint the connecting weight $0$. The latter endpoint has positive coordinate, since the two coordinates sum to $d\ge2$. The two connecting weights sum to $-1=d-D$, and all conditions of \eqref{eq:insert} hold. We have proved that $d\notin S$. The interval in \eqref{eq:interval} ends above or at $d$ since $y>d$, and it does not contain $d$. It must begin at $d+1$ or later. Thus $y\ge2d+1$, proving \eqref{eq:restrictions}.
\end{proof}
\begin{lemma}\label{lem:first}
The first gap greater than one at an index not exceeding $x$ occurs in only one collection and is equal to two.
\end{lemma}
\begin{proof}
It suffices to show that $h=1$. Suppose to the contrary that $h\ge2$. By \eqref{eq:restrictions}, $d\ge3$. None of $-1,0,1$ belongs to $S$. Choose the least weight $w\in S$ with $w<M$ and $w\equiv-1,0,1\pmod D$. Such a weight exists by \eqref{eq:interval}, since $D-1$ consecutive integers represent all but one residue class modulo $D$ and $y-1<M$.

Write the coordinates of the endpoints of the edge of weight $w$ as $P=iD+r$ and $Q=jD+s$, where $i,j\ge0$ and $0\le r,s<D$. Since $w\equiv-1,0,1\pmod D$, the sum $r+s$ is one of $0,1,D-1,D,D+1$. We may interchange the two endpoints. In the following table we give possible choices for $f,g$ in \eqref{eq:insert}.
\begin{center}\small
\begin{tabular}{cccc}
\toprule
$r+s$&Additional conditions&$f$&$g$\\
\midrule
$D-1$&$s\ge1$&$iD-1$&$jD$\\
$D$&$s\ge2$&$iD-1$&$jD+1$\\
$0$&$j\ge1$&$iD-1$&$(j-1)D+1$\\
$D+1$&$r,s\ge2$&$iD$&$jD+1$\\
$1$&$r=0,\ s=1,\ i\ge1$&$(i-1)D+1$&$jD$\\
\bottomrule
\end{tabular}
\end{center}
For the first two rows, interchange the endpoints if necessary so that $s\ge1$ or $s\ge2$, respectively. In the third row $i+j\ge1$ since $w>0$. In the fourth row $r,s\ge2$ follows from $r,s<D$. In the last row the residues must be $0$ and $1$. In every row $f+g=P+Q-D$. The displayed conditions give $f<P$ and $g<Q$. The candidates are at least $-1$ and have different residues among $-1,0,1$ modulo $D$. Each is smaller than $w$, and by the minimal choice of $w$ neither belongs to $S$. Thus each row would give \eqref{eq:insert}. The only possibility not covered by the table is $r=0,s=1,i=0$. Hence the chosen edge has coordinates $0,W$, where
\begin{equation}\label{eq:W}
 W=kD+1,\qquad k\ge1,\qquad W<M.
\end{equation}
In particular, by the definition of $w$,
\begin{equation}\label{eq:missingres}
 -1\le v<W,\quad v\equiv-1,0,1\pmod D\quad\Longrightarrow\quad v\notin S.
\end{equation}
For the rest of this proof call the collection containing $0$ the $Q$ collection and the other the $P$ collection, writing $Q(v)$ and $P(v)$ for vertices of coordinate $v$. The least coordinate in the $P$ collection is $h$ because the minimum edge has weight $h$. In particular $P(0)$ does not exist. The vertex $Q(0)$ has neighbors $P(h)$ and $P(W)$, since the minimum edge and the chosen edge both occur. It cannot have any other neighbor in a path.

We first establish a consequence of \eqref{eq:missingres}. If $2\le u\le d$ and $u\notin S$, then
\begin{equation}\label{eq:propagation}
\begin{aligned}
 nD+u&\notin S&& (n\ge0,\ nD+u<W),\\
 nD+u-1&\notin S&& (n\ge1,\ u<d,\ nD+u-1<W).
\end{aligned}
\end{equation}
For $u=d$ the first assertion follows directly from \eqref{eq:missingres}, since $d=D-1$. For $u<d$, prove the first assertion by induction on $n$, and then prove the second one using the first. The initial assertion for $n=0$ is the hypothesis. Suppose there is an edge of a weight in question and decompose its endpoint coordinates as $iD+r,jD+s$ as before. The following table gives candidate connecting weights.
\begin{center}\small
\begin{tabular}{cccc}
\toprule
$r+s$&Additional conditions&$f$&$g$\\
\midrule
$D+u$&$r\ge1,\ s>u$&$iD$&$jD+u$\\
$u$&$r\ge1,\ j\ge1$&$iD$&$(j-1)D+u$\\
$D+u-1$&$s>u$&$iD-1$&$jD+u$\\
$u-1$&$j\ge1$&$iD-1$&$(j-1)D+u$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows concern the first assertion. In the first row both residues are at least $u+1$. In the second row $n=i+j\ge1$, and the endpoints can be arranged with $r\ge1,j\ge1$ unless one endpoint has coordinate $0$. Such an endpoint would have to be $Q(0)$, whose two incident weights are $h$ and $W$. The weight under consideration is greater than $d>h$ and less than $W$, so this is impossible. The last two rows concern the second assertion. In the third row at least one residue exceeds $u$, for otherwise $D+u-1\le2u$ would contradict $u<d$. In the fourth row $i+j=n\ge1$, so we can arrange $j\ge1$.

In every row the candidates are distinct because their residues differ. They are at least $-1$, smaller than the respective endpoint coordinates, and sum to the weight of the edge minus $D$. The first candidate is absent by \eqref{eq:missingres}. In the first two rows the second candidate is congruent to $u$ modulo $D$ with smaller quotient than $n$. In the last two rows it is also congruent to $u$ and is smaller than the weight under consideration. The first assertion thus ensures its absence when proving the second assertion. The resulting application of \eqref{eq:insert} gives a contradiction in each case. This proves \eqref{eq:propagation}.

Apply \eqref{eq:insert} to the edge of weight $W$, taking connecting weights $-1$ at coordinate $0$ and $W-d$ at coordinate $W$. Since $-1\notin S$, we must have $W-d\in S$. By \eqref{eq:W}, $W-d=(k-1)D+2$. If $2\notin S$, this contradicts \eqref{eq:propagation} with $u=2$. Therefore $2\in S$, and $h=2$.

We can now incorporate $Q(0)$ into the lower path. The two collections have coordinates $-d,\ldots,-1$ in $P$ and $-d,\ldots,0$ in $Q$. Lemma~\ref{lem:arithmetic} gives a path between $Q(-d+1)$ and $Q(-1)$, since their coordinates sum to $-d$ and the vertices are different. Its weights fill $[-2d,-1]_{\Z}$. Replace the part $P(W),Q(0),P(2)$ by this path joined at the indicated endpoints. The connecting weights are $W-d+1$ and $1$. Since $1$ is absent, minimality forces $W-d+1=(k-1)D+3\in S$. Using \eqref{eq:propagation} with $u=3$ gives $3\in S$. Since $d\notin S$, we have $d\ge4$.

Let $\mu$ be the least integer at least $3$ which is not in $S$. Thus $4\le\mu\le d$. The weights $2,3,\ldots,\mu-1$ force the following consecutive part of the upper path, possibly read in reverse order,
\begin{equation}\label{eq:segment}
 P(W),Q(0),P(2),Q(1),P(3),Q(2),\ldots.
\end{equation}
Here the segment stops once the weight $\mu-1$ is reached. Indeed, the first two displayed edges are already known. The weight $3$ can only join $P(2)$ to $Q(1)$, since $Q(0)$ has two neighbors and the least $P$ coordinate is $2$. Inductively, after the edge of weight $2j-1$ has been forced, all vertices of smaller coordinates already have two incident edges except for the exposed endpoint $Q(j-1)$. Any edge of weight $2j$ that can still occur must have coordinates at least $j+1$ in $P$ and $j-1$ in $Q$. The only possibility is their sum $2j$. After that edge, the corresponding least coordinates are $j+1$ and $j$, which force the edge of weight $2j+1$. The vertex $P(W)$ cannot occur in an edge of these small weights because $W>\mu-1$. This proves \eqref{eq:segment}.

We next replace a part of \eqref{eq:segment} together with the lower vertices. The endpoints of the replaced part will remain fixed. Its connecting edge of weight $W$ is not the maximum edge, and its other old weights are less than $W$, so the maximum edge is retained throughout.

If $k=1$, then $W=d+2$. Replace the part from $P(W)$ to $Q(1)$ as follows. Join $P(W)$ to $Q(-d+1)$ with weight $3$. Traverse the two collections $[-d,-2]_{\Z}$ using Lemma~\ref{lem:arithmetic} from $Q(-d+1)$ to $P(-3)$. Their weights are $[-2d,-4]_{\Z}$. Then visit $Q(0),P(2),Q(-1),P(-1),Q(1)$, in this order. The additional weights are $-3,2,1,-2,0$. Thus the vertices used are precisely those removed together with the lower vertices, and all the new weights are distinct. The positive weights $2$ and $3$ belonged to the removed segment, the others were absent from the upper path, and the minimum weight $-2d$ occurs. This is a contradiction. Hence $k\ge2$.

Put $s=\lfloor\mu/2\rfloor$. We retain $P(W)$ and replace the next $\ell$ vertices in \eqref{eq:segment}, along with all the lower vertices. We choose the new first vertex $Q(-d+r)$ and the last vertex as follows.
\begin{center}\small
\begin{tabular}{cccc}
\toprule
Condition&$\ell$&$r$&Last vertex\\
\midrule
$\mu=d=2s+1$&$2s$&$2s-1$&$P(s+1)$\\
Otherwise&$2s-1$&$2s-2$&$Q(s-1)$\\
\bottomrule
\end{tabular}
\end{center}
In both cases the last vertex is the last of the $\ell$ original vertices, which is preserved. The new connecting weight from $P(W)$ is
\[
 W-d+r=(k-1)D+r+2.
\]
If $\mu$ is even, $r+2=\mu$. If $\mu$ is odd and equals $d$, again $r+2=\mu$. If $\mu$ is odd and less than $d$, $r+2=\mu-1$. In all cases \eqref{eq:propagation} shows that the new connecting weight is absent from $S$, since it is less than $W$. It is also greater than $\ell$ because $k\ge2$ and $D>d\ge\mu$. The other old weights of the replaced part are $2,\ldots,\ell$. Consequently, we need only construct the lower replacement with distinct internal weights no greater than $\ell$ and with minimum weight $-2d$. Any weight below $2$ was absent from the old upper path, and each of its weights from $2$ to $\ell$ has been removed.

Add $d$ to the coordinate of every replacement vertex except $P(W)$. Each internal weight then increases by $2d$. We now need the new weights to be distinct, at most $2d+\ell$, and to include $0$. All intervals in the following tables are integer intervals. The notation $P(v),Q(v)$ refers to these translated coordinates until the end of the construction. Each row describes an arithmetic path, and the rows are joined in their listed order. We verify that the prescribed endpoints exist, that the rows partition the vertices, and that the connecting weights are separated from the internal weights.

First suppose $\mu=d=2s+1$. The translated collections are
\[
 P=[0,2s]_{\Z}\cup[2s+3,3s+2]_{\Z},\qquad Q=[0,3s]_{\Z}.
\]
Use the following four paths.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{ccccc}
\toprule
$P$&$Q$&First vertex&Last vertex&Weights\\
\midrule
$[s+1,2s]$&$[s,2s-1]$&$Q(2s-1)$&$P(s+1)$&$[2s+1,4s-1]$\\
$\varnothing$&$\{3s\}$&$Q(3s)$&$Q(3s)$&$\varnothing$\\
$[0,s]$&$[0,s-1]$&$P(s)$&$P(0)$&$[0,2s-1]$\\
$[2s+3,3s+2]$&$[2s,3s-1]$&$Q(2s)$&$P(3s+2)$&$[4s+3,6s+1]$\\
\bottomrule
\end{tabular}
\end{center}
The first and fourth rows have equal collection sizes $s$, and their endpoint sums are $3s$ and $5s+2$, as required by \eqref{eq:endpoint} after translation. The third row has one more $P$ vertex and its endpoints sum to $s$. Thus all rows are permitted by Lemma~\ref{lem:arithmetic}. The four rows partition the two collections and alternate at their joins. Their connecting weights are $4s+1,4s,2s$, which are distinct and outside the three nonempty internal intervals. The first and last vertices are the required translated vertices $Q(2s-1)$ and $P(3s+2)$. Weight $0$ occurs and the largest weight is at most $6s+1<2d+\ell=6s+2$.

In the other cases $\ell=2s-1$, $r=2s-2$, $d\ge2s$ and $s\ge2$. The translated collections are
\[
 P=[0,d-1]_{\Z}\cup[d+2,d+s]_{\Z},\qquad Q=[0,d+s-1]_{\Z}.
\]
We seek a path from $Q(2s-2)$ to $Q(d+s-1)$. Let $u=d-s$. If $d\ge3s-1$, then $u\ge2s-1$. Use the following rows in order.
\begin{center}\footnotesize\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{ccccc}
\toprule
$P$&$Q$&First vertex&Last vertex&Weights\\
\midrule
$[0,u-1]$&$[0,u-1]$&$Q(2s-2)$&$P(u-2s+1)$&$[0,2u-2]$\\
$[d+2,d+s]$&$[d-1,d+s-2]$&$Q(d+s-2)$&$Q(d-1)$&$[2d+1,2d+2s-2]$\\
$[u,d-1]$&$[u,d-2]$&$P(d-1)$&$P(u)$&$[2u,2d-3]$\\
$\varnothing$&$\{d+s-1\}$&$Q(d+s-1)$&$Q(d+s-1)$&$\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
In the first row the endpoint sum is $u-1$. The second row has $s$ column vertices and $s-1$ row vertices, and its endpoint sum is $2(d-1)+s-1$. The third row has $s$ row vertices and $s-1$ column vertices, and its endpoint sum is $2u+s-1$. The endpoints in the second and third rows are different since $s\ge2$. Thus Lemma~\ref{lem:arithmetic} applies to each nonsingleton row. The connecting weights, obtained by adding the last coordinate in each row to the first in the next row, are $2u-1,2d-2,2d-1$. They lie in gaps between the internal intervals and are distinct. Each vertex occurs in precisely one row, and the endpoints and the bounds on the weights are as required.

It remains to treat $2s\le d\le3s-2$. Then $s\le u\le2s-2$. Choose $\varepsilon\in\{0,1\}$ as specified below. Use the following rows in order.
\begin{center}\footnotesize\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{ccccc}
\toprule
$P$&$Q$&First vertex&Last vertex&Weights\\
\midrule
$[u+1,d-1]$&$[u,d-2]$&$Q(2s-2)$&$P(2u-s+1)$&$[2u+1,2d-3]$\\
$[d+2,d+s]$&$[d-1,d+s-2]$&$Q(3s-2-\varepsilon)$&$Q(2u-1+\varepsilon)$&$[2d+1,2d+2s-2]$\\
$[0,u]$&$[0,u-1]$&$P(1-\varepsilon)$&$P(u-1+\varepsilon)$&$[0,2u-1]$\\
$\varnothing$&$\{d+s-1\}$&$Q(d+s-1)$&$Q(d+s-1)$&$\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
For the first row $u\le2s-2\le d-2$ and $u+1\le2u-s+1\le d-1$. The endpoint sum is $2u+s-1$, as required for the two collections of size $s-1$. In the second row both endpoints lie between $d-1=u+s-1$ and $d+s-2=u+2s-2$, since $s\le u\le2s-2$. Their sum is $3s+2u-3=2(d-1)+s-1$. In the third row the two row endpoints have sum $u$. For $u=2$, necessarily $s=2$, and $\varepsilon=1$ gives distinct endpoints in both rows. If $u\ge3$, the endpoints of the third row are different for either choice. The second row requires $2(u+\varepsilon)\ne3s-1$, so at least one choice is possible. This verifies the hypotheses of Lemma~\ref{lem:arithmetic} in each row. The rows partition the collections, and their connecting weights are $2d-1-\varepsilon,2u,2d-2+\varepsilon$. These three numbers are distinct because $d-u=s\ge2$, and none is in the internal intervals. Weight $0$ occurs and the largest weight is at most $2d+2s-2<2d+\ell$.

In each case translating back gives the desired replacement. Together with the new connecting edge it produces an admissible path in the original instance. This contradiction shows that $h=1$. Since $r_d-r_{d-1}$ and $c_d-c_{d-1}$ are positive integers with sum $h+2=3$, one equals $1$ and the other equals $2$.
\end{proof}

\section{Paths on two sets of consecutive integers with one term omitted}\label{sec:omitted}
We require one further construction before excluding the possibility of a second gap greater than one. The following lemma is independent of the minimal counterexample.
\begin{lemma}\label{lem:omitted}
Let $d\ge3$, $1\le t<d$ and $m=d+t$. Consider two collections with coordinates
\[
 I=[0,m]_{\Z}\setminus\{t\},\qquad J=[0,m-1]_{\Z}.
\]
For $u\in\{1,2\}$ and $0\le i\le m-u$, call $i$ available if there is an alternating spanning path from coordinate $i$ in $I$ to coordinate $m-u-i$ in $J$ with distinct weights. Both extreme indices are available, and at least one of each pair of consecutive indices is available. Moreover, each such path contains the edge joining the largest coordinates of the two collections.
\end{lemma}
\begin{proof}
Write $I_i,J_j$ for the vertices of coordinates $i,j$ in the respective collections. In particular $I_t$ does not exist. Set $j=m-u-i$. Any path with the prescribed endpoints and distinct weights has $2m-1$ weights in $[0,2m-1]_{\Z}$, so exactly one integer is omitted. The sum of the coordinates is
\[
 \frac{m(m+1)}2-t+\frac{m(m-1)}2=m^2-t.
\]
Counting the contribution of the endpoints once and the internal vertices twice, we find that the omitted weight is
\[
 m(2m-1)-\bigl(2m^2-2t-i-j\bigr)=2t-u.
\]
This is less than $2m-1$, so the maximum edge must occur in every such path.

We begin with two decompositions that will be used several times. First, if $k=t-1>0$ and one prescribed endpoint is below $k$ while the other is at least $k$, take the lower collections $[0,k-1]_{\Z}$ and $[0,k-1]_{\Z}$. Suppose $i<k\le j$. Traverse the lower collections from $I_i$ to $J_{k-1-i}$ by Lemma~\ref{lem:arithmetic} and join to $I_{k+i}$ with weight $2k-1$. The vertex $I_{k+i}$ belongs to the remaining collection unless $i=1$, in which case it is the omitted vertex. More generally, the remainder, after subtracting $k$ from its two collections, has parameter $m-k=d+1$, omitted coordinate $1$, and prescribed endpoint coordinates $i,j-k$. If a path for these endpoints exists, then the join is valid. When $j<k\le i$, traverse the lower collections from $J_j$ to $I_{k-1-j}$ and join to $J_{k+j}$ instead. The remaining endpoints after translation are $i-k,j$. In either case their sum is $(m-k)-u$. The connecting weight is $2k-1$, lying strictly between the greatest lower weight $2k-2$ and the least possible remaining weight $2k$. Thus any path for the stated smaller instance yields the desired path for the original instance.

Second, let $t<k<m$. The upper collections $[k+1,m]_{\Z}$ in $I$ and $[k,m-1]_{\Z}$ in $J$ have equal size. The lower collections are $[0,k]_{\Z}\setminus\{t\}$ and $[0,k-1]_{\Z}$. If the prescribed endpoints lie in different parts, take the upper arithmetic path from its prescribed endpoint. Its two endpoints have coordinate sum $m+k$ by Lemma~\ref{lem:arithmetic}. Suppose the lower instance has a path from its prescribed endpoint to an endpoint in the other collection such that the two lower endpoint coordinates sum to $k-u$. The two unused endpoints of the paths lie in opposite collections, and their sum is
\[
 (m+k)+(k-u)-(m-u)=2k.
\]
The lower weights are at most $2k-1$ and the upper weights are at least $2k+1$. Hence joining these two paths with weight $2k$ gives the desired path. In the applications below we choose $k=\min(i,j)+u$, so the other endpoint of the lower instance has coordinate $0$. The decomposition itself works for any smaller parameters for which the requisite paths exist.

\proofpart{Paths with one endpoint of coordinate zero}
For $u=1$, a slightly more general construction suffices. If $i<t\le j$ or $j<t<i$, take $[0,t-1]_{\Z}$ in both collections as the lower part. The upper collections are $[t+1,m]_{\Z}$ and $[t,m-1]_{\Z}$. Both parts have equal sizes in their two collections, and the prescribed endpoints are in different parts. The endpoint sums of the two arithmetic paths are $t-1$ and $m+t$, respectively, giving the connecting weight $2t$. The internal weights lie in $[0,2t-2]_{\Z}$ and $[2t+1,2m-1]_{\Z}$, so all weights are distinct. In particular this gives both paths with a zero endpoint when $u=1$ and $1\le t<m-1$. When $t=m-1$, it also gives the path from $I_0$ to $J_t$, the zero endpoint case in which the prescribed $I$ vertex exists.

For $u=2$, we prove the existence of paths with a zero endpoint whenever $1\le t<m$ and $d=m-t$ is either $1$ or at least $3$. If $t>1$, the first decomposition reduces the problem to $t=1$ without changing $d$, and still with one endpoint of coordinate $0$. We may therefore assume $t=1$ and $m=d+1$. When $i=0$, start with $I_0,J_1$. The remaining collections, including $J_1$, are $I=[2,d+1]_{\Z}$ and $J=[0,d]_{\Z}$. Apply Lemma~\ref{lem:arithmetic} with $J$ as the larger collection and start at $J_1$. The other endpoint is $J_{d-1}$. The two endpoints differ when $d=1$ or $d\ge3$, and the internal weights are at least $2$, so they are distinct from the first weight $1$.

When $j=0$ and $d=1$, the preceding construction already gives the desired endpoints. When $j=0$ and $d=3$, use
\[
 I_2,J_1,I_0,J_2,I_3,J_3,I_4,J_0.
\]
Its weights are $3,1,2,5,6,7,4$, all distinct. For $d\ge4$ take $k=2$ in the second decomposition. The lower instance has omitted coordinate $1$ and parameter $d'=1$, and its endpoints both have coordinate $0$ in opposite collections. The upper endpoint $I_{d-1}$ belongs to the upper collection because $d-1\ge3$. The auxiliary case and the second decomposition give the required path. This proves the assertion for zero endpoints.

\proofpart{Paths with both endpoints near or above the omitted coordinate}
Return to the hypotheses of the lemma. For $u=1$, the preceding construction for endpoints on opposite sides of $t$ permits us to assume $i>t$ and $j\ge t$, apart from the missing vertex $i=t$. Indeed, if both endpoints were below $t$, their sum would be at most $2t-2<m-1$. For $u=2$, first assume $i,j\ge t-1$ and $i\ne t$.

If $j\ge i+u$, use the second decomposition with $k=i+u$. The lower endpoints are $i,0$ and the upper endpoint is $J_j$. We have $k>t$ since $i>t$ for $u=1$ and $i\ge t-1$ for $u=2$. Also $k\le j<m$. For $u=2$ the lower parameter $k-t$ is either $1$ or at least $3$, since $i\ne t$. For $u=1$ the lower instance has a zero endpoint and $k-t\ge2$, so the earlier construction applies. For $u=2$ it applies since $k-t$ is either $1$ or at least $3$.

If $i\ge j+u+1$, use $k=j+u$. The lower endpoints are $0,j$ and the upper endpoint $I_i$ satisfies $i\ge k+1$. Again $t<k<m$. For $u=1$, the zero endpoint construction applies. For $u=2$, if $j=t-1$ then $k=t+1$, and we need lower endpoints $I_0,J_{t-1}$. The first decomposition reduces this case to $t=d=1$ if $t>1$, and the construction already given applies. If $j>t$, then $k-t\ge3$ and the zero endpoint construction applies. We leave only the possibility
\begin{equation}\label{eq:unresolved}
 u=2,\qquad j=t,\qquad i\ge t+3
\end{equation}
undetermined for now.

In the remaining cases the endpoints satisfy $-u\le j-i\le u-1$. We construct a cycle and then remove one edge. Split the collections into
\begin{center}\small
\begin{tabular}{ccc}
\toprule
&$I$&$J$\\
\midrule
Lower&$[0,t-1]$&$[0,t-u]$\\
Upper&$[t+1,m]$&$[t-u+1,m-1]$\\
\bottomrule
\end{tabular}
\end{center}
where the intervals are integer intervals. The lower path is obtained by traversing the lower vertices in alternating increasing order, starting at $J_0$ for $u=1$ and at $I_0$ for $u=2$. It ends at $I_{t-1}$ and has weights $[0,2t-u-1]_{\Z}$. If $t=1,u=2$, the lower path is just $I_0$. In the upper collections subtract $t+1$ from the $I$ coordinates and $t-u+1$ from the $J$ coordinates, and temporarily denote the translated collections by $R=[0,d-1]_{\Z}$ and $C=[0,d+u-2]_{\Z}$. Take an arithmetic path starting at $C_1$. It ends at $R_{d-2}$ for $u=1$ and at $C_{d-1}$ for $u=2$, by Lemma~\ref{lem:arithmetic}. In the latter case the larger collection has $d+1\ge4$ vertices, so the starting index $1$ is not exceptional.

Restore the upper coordinates, join the end of the lower path to the start of the upper path, and join the end of the upper path back to the start of the lower path. This yields a cycle. The upper internal weights fill $[2t-u+2,2m-1]_{\Z}$. The two connecting weights are $2t-u+1$ and $m-u$, respectively. To see the latter equality, for $u=1$ the upper endpoint has original coordinate $t+1+d-2=m-1$ and is joined to $J_0$. For $u=2$ it has original coordinate $t-1+d-1=m-2$ and is joined to $I_0$. Thus the cycle omits weight $2t-u$ and has two edges of weight $m-u$. Removing either of these two edges gives a spanning path with distinct weights. We seek to arrange that one of them has the prescribed endpoints.

If $u=2$ and $i=t-1$, then $j=d-1$. The condition $j-i\le1$ gives $d-t\le1$, so $d=t+1$ and $j=t$. The first connecting edge is $I_{t-1}J_t$ and has weight $m-u$, and its removal finishes the construction.

In all other cases both prescribed endpoints belong to the upper collections. In fact $i>t$ for $u=1$ and $i\ge t+1$ for $u=2$ after excluding $i=t-1,t$. The condition $j\ge t-u+1$ follows from the assumed bounds on $j$. In the translated upper collections their coordinates are $r=i-t-1$ and $c=j-t+u-1$, with
\begin{equation}\label{eq:forcededge}
 0\le r\le c\le r+2u-1,\qquad r+c=d-t-2\le d-3.
\end{equation}
We now show how to force the upper arithmetic path starting at $C_1$ to contain $R_rC_c$. After restoring the coordinates this edge has weight $m-u$, as required.

When $r\ge2$, start with $C_1,R_1,C_0,R_0,C_3$. The weights are $2,1,0,3$. The remaining collections, including the last vertex, begin at coordinate $2$ in each collection. Subtracting $2$ from each of them gives the same problem with $d,r,c$ replaced by $d-2,r-2,c-2$. The inequality $r+c\le d-3$ becomes the stronger inequality $r'+c'\le d'-5$ for the new parameters. The weights of the remainder before this subtraction are at least $4$. Repeating this construction reduces the question to $r=0$ or $r=1$, and each removed part has weights distinct from the remainder.

If $r=c=0$, any path given by Lemma~\ref{lem:arithmetic} contains the edge of weight $0$. Otherwise use one of the following initial paths, written as coordinate sequences alternating from $C$. The entry vertex is the next vertex and belongs to the remainder. The last column lists the weights of the initial path including the edge to the entry vertex. The upper limits of the remaining collections stay $d-1,d+u-2$.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{ccccc}
\toprule
$(r,c)$&Initial sequence&\shortstack{Remaining minima\\$(R,C)$}&Entry&Weights\\
\midrule
$(0,1)$&$1,0,0$&$(1,2)$&$R_2$&$[0,2]$\\
$(0,3),(1,1)$&$1,1,0,0$&$(2,2)$&$C_3$&$[0,3]$\\
$(0,2),(1,3)$&$1,2,3,1,0,0,2$&$(3,4)$&$R_4$&$[0,6]$\\
$(1,2),(1,4)$&$1,0,0,2,2,1$&$(3,3)$&$C_4$&$[0,5]$\\
\bottomrule
\end{tabular}
\end{center}
The list covers all possibilities in \eqref{eq:forcededge} with $r=0$ or $1$ except $(0,0)$. Each sequence contains the required edge, as one sees by reading consecutive pairs with their collection labels. Adding consecutive coordinates verifies the last column, and the smallest possible remaining weight is one greater than the largest listed weight. The entry vertex has index $1$ after translation in the collection in which it lies. In rows two and four, if $u=1$ the remaining collections have equal size. If $u=2$, the larger collection has at least four vertices, using $d\ge r+c+3$. Row three requires $u=2$ and the remaining collections have equal size. In row one they have equal size for $u=2$, and for $u=1$ the row collection has one extra vertex. Hence the sole exception to applying Lemma~\ref{lem:arithmetic} in the table is row one with $u=1,d=4$. This exception cannot arise after a reduction by $2$, because such a reduction gives $r+c\le d-5$. In the original problem it corresponds by \eqref{eq:forcededge} to $t=1,m=5,i=j=2$. In this case take the path with coordinate sequence
\[
 2,0,0,3,3,1,4,4,5,2,
\]
read alternately starting in $I$. Its weights are $2,0,3,6,4,5,8,9,7$, which are distinct. This completes the construction in the near endpoint cases.

\proofpart{The remaining indices}
We have proved that all indices other than $t$ are available for $u=1$. For $u=2$ and $i,j\ge t-1$, the only indices which may be unavailable are $i=t$ and those described in \eqref{eq:unresolved}.

If $u=2$ and $i<t-1$ or $j<t-1$, then the other endpoint exceeds $t-1$ since $i+j=d+t-2\ge2t-1$. Apply the first decomposition with $k=t-1$. The reduced instance has omitted coordinate $1$ and parameter $d+1$. If $i<t-1$, the reduced $J$ endpoint is $j-(t-1)=d-1-i\ge2$. Thus the only possible failure in the reduced instance is $i=1$, the omitted coordinate. If $j<t-1$, the reduced $I$ endpoint is $i-(t-1)\ge2$. By \eqref{eq:unresolved} with $t$ replaced by $1$, the only possible failure is $j=1$ and $i-(t-1)\ge4$, that is, $i\ge t+3$. Both cases with an endpoint equal to $1$ require $t\ge3$.

Consequently, besides the missing index $t$, the only possibly unavailable indices are $i=1$ when $t\ge3$, and indices $i\ge t+3$ for which $j=t$ or $j=1$, the latter again only when $t\ge3$. None of these indices is an extreme index. The index $1$ is at distance at least two from $t$, and the indices to the right of $t$ are at distance at least three from it. If both right indices occur, they differ by $t-1\ge2$. This proves that no two consecutive indices are unavailable, completing the proof.
\end{proof}

\section{Excluding a second gap greater than one}\label{sec:second}
\begin{lemma}\label{lem:second}
From either end, among the gaps whose indices do not exceed the starting index in that direction there is at most one gap greater than one in the two collections together.
\end{lemma}
\begin{proof}
As before, let $x$ be the starting index in the direction under consideration. Suppose that two gaps greater than one occur at indices at most $x$. By Lemma~\ref{lem:first} the first occurs in one collection only and equals $2$. Let its index be $d$ and let $m>d$ be the next index at which a gap greater than one occurs. We have $m\le x$.

\proofpart{The case $d=2$}
Temporarily call the collection in which the first gap occurs $Q$, and the other $P$. In the unshifted coordinates the two collections begin with $P=(0,1,2,\ldots)$ and $Q=(0,1,3,\ldots)$. Let $X,Y$ denote their coordinates of index $3$. Since $x\ge m\ge3$, \eqref{eq:collision} applies at index $3$. Substituting the first three coordinates into the two memberships and retaining only values greater than the preceding coordinate gives
\[
 X\in\{4,5,2+Y\},\qquad Y\in\{5,3+X\}.
\]
If $Y=5$, then $X=4,5,7$. If $Y=3+X$, then $X=4,5$ since $X=2+Y$ is impossible. Thus the possible pairs are $(4,5),(4,7),(5,5),(5,8),(7,5)$.

We give explicit replacements below. A string of digits denotes indices, read alternately in $P,Q$ unless otherwise indicated. For example, $31100223$ denotes $P_3,Q_1,P_1,Q_0,P_0,Q_2,P_2,Q_3$, where subscripts are now indices rather than coordinate labels. This path visits both collections of indices $0,\ldots,3$, with endpoints $P_3,Q_3$. Its weights are
\[
 X+1,2,1,0,3,5,Y+2.
\]
For $(X,Y)=(5,5)$, $(5,8)$, $(7,5)$ the first and last weights are respectively $(6,7)$, $(6,10)$, $(8,7)$, so all the weights are distinct. Replacing the minimum edge in the smaller instance obtained by removing indices $0,1,2$ gives a contradiction, as in the argument leading to \eqref{eq:collision}. Only $X=4$ and $Y=5,7$ remain.

If $x\ge4$, write $U,V$ for the coordinates of index $4$ in $P,Q$. Substituting in \eqref{eq:collision} gives the following possibilities and replacement strings.
\begin{center}\small
\begin{tabular}{cccc}
\toprule
$Y$&Possible $U$&Possible $V$&Replacement\\
\midrule
$5$&$5,7,9,4+V$&$7,9,5+U$&$4200311324$\\
$7$&$5,9,11,4+V$&$11,7+U$&$4200113324$\\
\bottomrule
\end{tabular}
\end{center}
For instance, when $Y=5$, the possible values in the first membership greater than $4$ are $2+3=5,2+5=7,4+5=9$, and $4+V$. The second membership gives $4+3=7,4+5=9$, and $U+5$. The calculation for $Y=7$ is identical except for replacing $5$ by $7$ and discarding candidates not exceeding the preceding coordinate. The weights of the two replacements are respectively
\[
\begin{gathered}
 U+3,3,0,4,5,2,6,7,V+2,\\
 U+3,3,0,1,2,5,11,9,V+2.
\end{gathered}
\]
For the first row, the fixed weights are $0,2,3,4,5,6,7$, whereas $U+3\ge8$ and $V+2\ge9$. If $U+3=V+2$, then $V=U+1$. The allowed values $U=5,7,9$ would require $V=6,8,10$, none of which is allowed for the corresponding $U$. If $U=4+V$, equality is impossible directly. For the second row the fixed weights are $0,1,2,3,5,9,11$. The possible values of $U+3$ are $8,12,14,V+7$, all outside this set, and $V+2$ is at least $13$. Equality would require $V=U+1$, but $V=11$ would then require $U=10$, which is not allowed, and $V=7+U$ cannot equal $U+1$. Thus both replacements have distinct weights. They contain the edge of weight $0$, and every other weight is smaller than the sum of the two index $4$ coordinates. They replace the minimum edge after removing the first four pairs, giving a contradiction.

If $x=3$, use the first four pairs as an initial path rather than as a replacement. Start in the original row collection $R$ and join the last vertex of this path to $R_4$, followed by the remaining vertices in alternating increasing order. We have $p-x\ge2$ by Lemma~\ref{lem:integer}, so the suffix contains both collections and the maximum edge. In the following table the digit strings begin in $R$, and the last column lists the values of $r_4>r_3$ for which the connecting weight would repeat a weight of the initial path.
\begin{center}\footnotesize
\begin{tabular}{cccc}
\toprule
Row coordinates&Column coordinates&Initial path&Forbidden $r_4$\\
\midrule
$0,1,2,4$&$0,1,3,5$&$30011322$&None\\
$0,1,2,4$&$0,1,3,7$&$30011322$&$5,6$\\
$0,1,2,4$&$0,1,3,7$&$30022311$&$7,8$\\
$0,1,3,Y$&$0,1,2,4$&$31100322$&None\\
\bottomrule
\end{tabular}
\end{center}
Here $Y$ is $5$ or $7$. The weights of the first two strings are $4,0,1,2,1+Y,Y+2,5$, where $Y=5$ or $7$ is the fourth column coordinate, and the joining weight is $r_4+3$. For the third string the weights are $4,0,3,5,9,8,2$, and the joining weight is $r_4+1$. For the last string the weights are $Y+1,2,1,0,4,7,5$, and the joining weight is $r_4+2$. These lists give precisely the forbidden values in the table. All suffix internal weights exceed both the connecting weight and the initial weights, because the suffix uses indices at least $4$ in both collections. The middle two forbidden sets are disjoint, so in every case at least one initial path works. This is a contradiction. Thus we may assume $d\ge3$.

\proofpart{The case $d\ge3$}
Call the collection with the first gap $P$ and the other $Q$. If $m>2d-1$, then through index $2d-1$ we have $Q_i=i$ and $P_i=i$ for $i<d$, $P_i=i+1$ for $i\ge d$, where we use the same letters for coordinates in this paragraph. By \eqref{eq:collision} at $i=2d-1$, $Q_i$ must belong to the diagonal sums $P_j+Q_j$ for $0\le j<i$ or the sums $Q_{j-1}+P_j$ for $1\le j\le i$. These candidates have consecutive increasing values up to $2d-2$, then the next value is $Q_{d-1}+P_d=2d$. They omit $2d-1$. Hence $m\le2d-1$.

Put $t=m-d$, so $1\le t<d$. The first $m$ vertices in the $P$ collection have coordinates $[0,m]_{\Z}\setminus\{d\}$ and the first $m$ vertices in the $Q$ collection have coordinates $[0,m-1]_{\Z}$. Subtract $m$ from all $P$ coordinates and $m-1$ from all $Q$ coordinates. The first $m$ vertices in each collection then have coordinates in the sets
\[
 -I=-\bigl([0,m]_{\Z}\setminus\{t\}\bigr),\qquad -J=-[0,m-1]_{\Z},
\]
respectively. Every remaining coordinate is positive and the least remaining edge weight is at least $3$, since at index $m$ there is another gap greater than one. The prescribed start remains among the upper vertices. Minimality gives an admissible upper path, since the upper instance is not exceptional by Lemma~\ref{lem:long} and the discussion of \eqref{eq:collision}. Let $S$ denote its weight set and $M$ its maximum weight. In particular $1,2\notin S$.

Suppose there is a weight in $S$ less than $M$ and congruent to $1$ or $2$ modulo $m$, and choose the least such weight $w$. Write the coordinates of its two endpoints as $P=km+r$ and $Q=lm+s$, where $k,l\ge0$ and $1\le r,s\le m$. Here $P$ is the coordinate in the collection whose lower coordinates are $-I$, and $Q$ is the coordinate in the collection whose lower coordinates are $-J$. To insert the lower vertices, join the endpoint of coordinate $P$ to the lower vertex of coordinate $-j$ in $-J$, and the endpoint of coordinate $Q$ to the lower vertex of coordinate $-i$ in $-I$. The new connecting weights are $P-j$ and $Q-i$.

If $r+s=m+1$ or $m+2$, consider the two choices
\[
 (i,j)=(s-1,r-2)\quad\text{or}\quad(i,j)=(s-2,r-1).
\]
Their sums are $m-2$ or $m-1$, respectively according to the value of $r+s$. When both choices give nonnegative coordinates in the allowed endpoint range, at least one is available by Lemma~\ref{lem:omitted}, since the two $i$ values are consecutive. If $r=1$, then $s=m$ and the second choice gives the extreme index $i=m-2,j=0$. If $s=1$, then $r=m$ and the first choice gives $i=0,j=m-2$. In each case the extreme index is available. For the two choices the corresponding connecting weights are $km+2,lm+1$ and $km+1,lm+2$. They are positive, distinct, less than $w$, and congruent to $1$ or $2$ modulo $m$.

The only other possible residue sum is $r+s=2$, so $r=s=1$ and $k+l\ge1$ because $w\ge3$. If $k\ge1$, choose $(i,j)=(0,m-1)$, giving weights $(k-1)m+2,lm+1$. Otherwise $l\ge1$, and choose $(i,j)=(m-1,0)$, giving weights $km+1,(l-1)m+2$. The extreme endpoints are available by Lemma~\ref{lem:omitted}, and the connecting weights again have the required properties.

In every case the two connecting weights are absent from $S$ by the minimal choice of $w$. The path through the lower vertices is obtained by negating the coordinates of the path in Lemma~\ref{lem:omitted}, so all its internal weights are nonpositive and distinct. The lemma also ensures that the edge of least weight occurs after negation. Replacing the chosen upper edge thus gives an admissible path in the original instance, contrary to minimality. We have proved
\begin{equation}\label{eq:secondres}
 w\in S,\quad w<M\quad\Longrightarrow\quad w\not\equiv1,2\pmod m.
\end{equation}
Finally let the upper path end at coordinate $y=km+r$, with $1\le r\le m$. If $r=1$, join it to the lower vertex of coordinate $0$ in the opposite collection. Otherwise use a lower vertex of coordinate $-(r-1)$ or $-(r-2)$ in that collection. Lemma~\ref{lem:omitted} with $u=1$ ensures that at least one of these two endpoints permits a path through the lower vertices. When the prescribed lower endpoint is in $J$, this follows by writing $i=m-1-j$, which sends consecutive indices to consecutive indices and extreme indices to extreme indices. In each case the joining weight is $km+1$ or $km+2$, hence positive and at most $y$. Since every upper coordinate is strictly smaller than $M$ (the largest coordinate in the other collection is positive), the joining weight is absent by \eqref{eq:secondres}. Appending the lower path gives the required minimum edge while retaining the maximum edge. This final contradiction proves the lemma.
\end{proof}

\section{Proof of Proposition \ref{prop:main}}\label{sec:propproof}
Return to the original direction with $a\le b=p-a$. Lemmas~\ref{lem:first} and~\ref{lem:second} imply that among the gaps of indices $1,\ldots,a$ in both collections, at most one is greater than one, and it equals $2$. In the reversed direction the same holds for gaps of indices at most $b$. In the row collection the reversed indices correspond to original gap indices $p-b+1=a+1$ through $p$. In the column collection they correspond to indices $q-b+1$ through $q$, beginning at $a+1$ if $q=p$ and at $a$ if $q=p-1$. The two ranges together cover all gaps. Consequently there are at most two gaps greater than one in total, and each equals $2$.

If there is no such gap, Lemma~\ref{lem:arithmetic} applies. If there is exactly one, choose a direction in which it occurs at index $d$ not exceeding the starting index. Remove the first $d$ pairs and subtract $d$ from all coordinates as in Section~\ref{sec:first}. The remaining two collections consist of consecutive integers and the least edge weight is $1$. The upper path, having distinct weights, uses every integer from $1$ to its maximum weight. This contradicts $d\notin S$ and $M\ge y\ge2d+1$ from Lemma~\ref{lem:restrictions}.

Hence there are exactly two gaps of size $2$. One is seen in the forward range, at an index $d\le a$, and the other in the reversed range, at an index $e\le b$. They are distinct and the gap of index $e$ in the reversed direction is beyond index $d$ in the original direction. Indeed, if a gap were in both controlled ranges, any other gap would violate Lemma~\ref{lem:second} in at least one direction.

Remove the first $d$ pairs from the original instance, subtract $d$ from both collections, and take an admissible upper path. Let its last coordinate be $y$. Lemma~\ref{lem:restrictions} gives $y\ge2d+1$. Before subtracting $d$, every coordinate is at most $p+2$ since each of the two gaps contributes at most one extra unit beyond its index. Therefore $y\le p+2-d$, which implies $3d\le p+1$. The reversed argument gives
\begin{equation}\label{eq:bounds}
 3d\le p+1,\qquad 3e\le p+1.
\end{equation}
The upper path has $m=p+q-2d+1$ edges. Its least weight is $1$ and its greatest weight is $m+1$, since the sum of the greatest coordinates before translation was $p+q+2$. Thus its weights consist of all integers from $1$ to $m+1$ except one, which by Lemma~\ref{lem:restrictions} is $d$. The first coordinates of the two upper collections sum to $1$. Subtract each first coordinate from its own collection to make both initial coordinates zero. Each edge weight decreases by $1$. The sum of the new weights is consequently
\begin{equation}\label{eq:weightsum}
 \frac{m(m-1)}2+(m+1-d).
\end{equation}
Indeed, before the last translations the weights differ from $1,\ldots,m$ only by replacing $d$ with $m+1$.

We calculate the same sum from the vertices. After the last translations, the coordinates would be $0,\ldots,p-d$ and $0,\ldots,q-d$ if the second gap were absent. The second gap increases exactly the last $e$ coordinates in one collection by $1$, because its index counted from the reversed direction is $e$. Thus the sum of all coordinates exceeds the sum of the indices by $e$. Write the new starting coordinate as $a-d+\eta$, with $\eta\ge0$, and the new last coordinate as $y-\beta$, with $\beta\in\{0,1\}$ the first coordinate subtracted from the collection containing the last vertex. Counting the internal vertices twice and the two endpoints once, and using \eqref{eq:weightsum}, we have
\[
\begin{split}
 \frac{m(m-1)}2+(m+1-d)
  ={}&(p-d)(p-d+1)+(q-d)(q-d+1)+2e\\
     &{}-(a-d+\eta)-(y-\beta).
\end{split}
\]
To check the resulting identity, put $v=p-d$. If $q=p$, then $m=2v+1$ and the difference between $2v(v+1)$ and $m(m-1)/2$ is $v$. If $q=p-1$, then $m=2v$ and the difference between $v(v+1)+(v-1)v$ and $m(m-1)/2$ is again $v$. It follows in either case that
\begin{equation}\label{eq:endidentity}
 y-\beta=b+2e-\eta-(m+1-d).
\end{equation}
Using $y\ge2d+1$ and $\beta\le1$ in \eqref{eq:endidentity}, and recalling that $\eta\ge0$, we obtain
\[
\begin{aligned}
 b&\ge2d-2e+m+1-d\\
  &=p+q+2-d-2e\\
  &\ge q+1\ge p.
\end{aligned}
\]
The penultimate inequality follows from $d+2e\le p+1$, which is a consequence of \eqref{eq:bounds}. However, $b=p-a<p$, a contradiction. This proves Proposition~\ref{prop:main}.

\section{Proof of Theorem \ref{thm:main}}\label{sec:mainproof}
Arrange the original numbers as $x_1<\cdots<x_n$. Put $N=\lceil n/2\rceil$. Replacing all numbers by their negatives if necessary, we may suppose the prescribed starting point belongs to the first $N$ numbers. Set $p=N-1$ and $q=n-N-1$. Define the two collections by
\[
 R_i=x_{N-i},\qquad r_i=x_N-x_{N-i}\qquad(0\le i\le p),
\]
\[
 C_j=x_{N+1+j},\qquad c_j=x_{N+1+j}-x_{N+1}\qquad(0\le j\le q).
\]
The coordinates are strictly increasing in their respective collections, $r_0=c_0=0$ and $q=p$ or $q=p-1$. For some $a$ the prescribed start is $R_a$. Write $g=x_{N+1}-x_N>0$. Every edge between the two collections has distance
\begin{equation}\label{eq:distance}
 |R_i-C_j|=g+r_i+c_j.
\end{equation}
By \eqref{eq:distance}, any alternating spanning path with distinct weights has distinct consecutive distances in the original set. Proposition~\ref{prop:main} thus proves the theorem except when $q=p-1$, $p=2a\ge2$, and both coordinate sequences are arithmetic progressions with a common difference $u>0$.

If $g\ne u$, begin with $R_a,R_{a-1}$, whose distance is $u$. Delete $R_a$. The remaining collections have equal sizes, so Proposition~\ref{prop:main} gives an alternating spanning path beginning at $R_{a-1}$. All its distances are of the form $g+ju$ for a nonnegative integer $j$, by \eqref{eq:distance} and the arithmetic structure of the coordinates. For $j\ge1$ this is strictly greater than $u$, and for $j=0$ it differs from $u$ because $g\ne u$. Therefore the initial edge causes no repetition.

If $g=u$, the original set is an arithmetic progression. This case also follows from Monopoli~\cite[Theorem 2]{Monopoli}. We give a direct construction for the particular remaining starting position. In this case $n=4a+1$ and the prescribed point has rank $a+1$. It suffices to work with the ranks $1,\ldots,4a+1$, since each rank difference corresponds to a distance multiplied by $u$. Reverse the sequence
\[
 1,n,2,n-1,\ldots,a,n-a+1,a+1.
\]
The resulting sequence begins at $a+1$, ends at $1$, and has distances $2a+1,2a+2,\ldots,4a$. The unused ranks are $a+2,\ldots,3a+1$. Join $1$ to $2a+1$ with distance $2a$, and traverse the unused ranks in the order
\[
 2a+1,2a+2,2a,2a+3,\ldots,a+2,3a+1.
\]
More precisely, this sequence consists of the pairs $(2a+1-j,2a+2+j)$ for $j=0,\ldots,a-1$, in increasing order of $j$. Its successive distances are $1,2,\ldots,2a-1$. The three sets of distances are disjoint and together cover $1,\ldots,4a$. Replacing the ranks by the corresponding original numbers completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\section*{Declaration of AI use}
The authors used GPT 6.3 Astra to assist in the preparation of this manuscript. The authors independently checked the content, including the mathematical arguments, and take full responsibility for the final manuscript.

\par\addvspace{16pt}
\needspace{11\baselineskip}
\begingroup
\small\raggedright
\noindent\textbf{Yuchen Ding}\par
\noindent School of Mathematics, Yangzhou University, Yangzhou 225002, China\par
\noindent HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest, Pf.\ 127, H-1364 Hungary\par
\noindent Email\quad\href{mailto:ycding@yzu.edu.cn}{\nolinkurl{ycding@yzu.edu.cn}}\par
\noindent ORCID\quad\href{https://orcid.org/0000-0001-7016-309X}{0000-0001-7016-309X}\par
\medskip
\noindent\textbf{Zihan Zhang}\par
\noindent School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, China\par
\noindent Email\quad\href{mailto:2211056@mail.nankai.edu.cn}{\nolinkurl{2211056@mail.nankai.edu.cn}}\par
\endgroup
\end{document}